\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A local parity criterion for site disorder chaos on hypergraphs},pdfauthor={Yan Ru Pei},pdfkeywords={spin glasses, site overlap, disorder chaos, hypergraphs, Gaussian noise}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\bd}{\partial}
\newcommand{\avg}[1]{\langle #1\rangle}
\title{A local parity criterion for site disorder chaos on hypergraphs}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 14, 2026\\[4pt]\small\href{https://doi.org/10.5281/zenodo.25218421}{https://doi.org/10.5281/zenodo.25218421}}
\begin{document}
\maketitle
\begin{abstract}
For Gaussian spin glasses on deterministic hypergraphs of bounded degree and edge size, we characterize when the site overlap vanishes in mean square under fixed partial resampling or Ornstein--Uhlenbeck noise. For every fixed integer \(r\), the fraction of vertices whose singleton is the symmetric difference of at most \(r\) edges must tend to zero, and this condition suffices. The criterion holds at every fixed positive inverse temperature and for uniform ground states. A Gaussian shift on the representing edges gives a lower bound uniform over the rest of the hypergraph. We construct connected, vertex-transitive, 3-uniform, 3-regular examples of linear ball growth in which the overlap concentrates at a strictly positive value. Thus the uncentered second moment need not vanish in the setting of the question of Chen, Kim and Sen. For even edge sizes, a pairing argument gives sub-Gaussian bounds for weighted overlaps.
\end{abstract}

\section{Site overlap and local parity}

Chen, Kim and Sen ask whether site disorder chaos holds on every deterministic sequence of 3-uniform hypergraphs with polynomial or exponential growth \cite[\S1.5, question 1]{CKS}. Kim repeats the question in \cite[\S3.3, question 1]{Kim}. In the sense of a vanishing uncentered second moment, the answer is negative even with linear ball growth and vertex transitivity. The obstruction is local. The spin products on a few edges can multiply to a single spin. For Gaussian couplings, the density of vertices with such representations determines whether the overlap vanishes.

Let \(G=(V,E)\) be a finite hypergraph on \(N\ge1\) vertices with \(2\le |e|\le\Delta\) for every edge. All spins are free and there is no field. Write \(\sigma_A=\prod_{x\in A}\sigma_x\) for \(A\subseteq V\). Given couplings \(J=(J_e)_{e\in E}\), the Gibbs law on \(\{-1,1\}^V\) assigns weight
\[
  \exp\bigl(\beta H_J(\sigma)\bigr), \qquad
  H_J(\sigma)=\sum_{e\in E}J_e\sigma_e .
\]
At \(\beta=\infty\) take the uniform law on maximizers of \(H_J\). Denote expectation under this law or the finite-temperature law by \(\avg{\cdot}_J\).

Initially the couplings are independent standard Gaussians. Fix \(0<q<1\) and an independent copy \(J'\). Under partial resampling, each \(J_e\) is retained with probability \(q\) and replaced by \(J'_e\) otherwise, independently over edges. Under Ornstein--Uhlenbeck noise take \(\widetilde J=qJ+\sqrt{1-q^2}\,J'\). Write \(\widetilde J\) for the perturbed couplings in either case. These are the two perturbations of \cite[Definition 1.2]{CKS} with \(q=e^{-t}\). Conditional on the pair of disorders, sample \(\sigma,\tau\) independently from their respective Gibbs laws at the same \(\beta\). Use \(\E,\Prob\) for the joint law, including the disorders. The site overlap is
\[
 R=\frac1N\sum_{x\in V}\sigma_x\tau_x .
\]

For \(F\subseteq E\), let \(\bd F=\mathop{\triangle}_{e\in F}e\) be its symmetric difference, the set of vertices incident to an odd number of edges of \(F\). For integers \(r\ge1\) define
\[
 S_r=\{x\in V:\ \bd F=\{x\}\text{ for some }F\subseteq E,\ |F|\le r\},
 \qquad \delta_r=\frac{|S_r|}{N}.
\]
We call such an \(F\) a witness for \(x\), since \(\prod_{e\in F}\sigma_e=\sigma_x\) identically. Let \(d(x,y)\) be the minimum number of hyperedges needed to travel from \(x\) to \(y\), with one step allowed between any two vertices of an edge. Thus \(d(x,x)=0\) and \(d(x,y)=\infty\) across components. Write \(B_r(x)=\{y:d(x,y)\le r\}\). Membership in \(S_r\) is determined inside \(B_r(x)\). Indeed, one can discard every component of a witness that misses \(x\), as each has empty boundary.

\begin{theorem}\label{thm:criterion}
Consider a sequence with \(N\to\infty\), vertex degrees bounded by \(D\) and edge sizes bounded by \(\Delta\), uniformly. Fix \(0<\beta\le\infty\) and \(0<q<1\). For either perturbation of standard Gaussian couplings,
\[
 \E R^2\longrightarrow 0
 \quad\Longleftrightarrow\quad
 \delta_r\longrightarrow 0\quad\text{for every fixed integer }r\ge1.
\]
More precisely, for every integer \(r\ge1\) there is a \(c_r>0\) depending only on \(r,D,\Delta,\beta,q\) such that in each finite volume
\begin{equation}\label{eq:two}
 c_r^2\delta_r^2\le(\E R)^2\le \E R^2
 \le \frac{\max_x|B_r(x)|}{N}+\delta_r^2+q^{r+1}.
\end{equation}
\end{theorem}

This gives the same criterion for all the indicated temperatures and noise levels. At \(\beta=0\) the replicas are independent uniform configurations and \(\E R^2=1/N\) on every hypergraph. At \(q=0\) the same identity follows by independent disorder and spin-flip symmetry after averaging over disorder.

Chatterjee's proof for the Edwards--Anderson ground state uses the geometry of the Hermite expansion of a two-spin correlation \cite[Theorem 1 and Lemma 1]{Ch}. Chen, Kim and Sen develop this argument for hypergraphs \cite[Lemmas 2.1--2.2]{CKS}. They prove a second-moment bound for even interactions and treat odd interactions in a random diluted model \cite[Theorems 1.3 and 1.5]{CKS}. Their Remark 2.6 already exhibits the obstruction to the path argument. The two edges \(\{1,2,3\}\) and \(\{2,3\}\) recover spin \(1\). Two such blocks joined by a bridge give a nonzero coefficient supported away from the bridge, even with a long connecting path.

The upper bound in \eqref{eq:two} follows by keeping track of the two separate components allowed by their parity argument. For the converse, parity alone gives no positive lower bound on the magnitude of a specified coefficient, as illustrated in \cite[Remark 2.3]{CKS}. We shift the mean of the couplings on a witness to force a bias at its vertex. A local energy comparison of this kind underlies the super-satisfied bond argument in Arguin and Hanson \cite[\S2.1]{AH}. Here a Gaussian change of measure converts the bias into a bound for the noisy site overlap. The argument permits arbitrary linear dependencies among the edge incidence vectors over \(\mathbb F_2\).

\section{Proof of the criterion}

\subsection{Parity of the spectral support}

We give the calculation for any spin product, since the same statement controls high moments. It is useful to allow couplings \(J_e=f_e(g_e)\) for independent standard normal \(g_e\) and odd measurable real functions \(f_e\). Apply either noise to \(g\) before taking \(f_e\). This includes independent resampling for arbitrary independent symmetric real couplings. Indeed, for \(u\ne0\) one can take \(f_e(u)\) to be \(\operatorname{sgn}(u)\) times the quantile of \(|J_e|\) at the half-normal distribution function of \(|u|\), and set \(f_e(0)=0\).

\begin{lemma}\label{lem:parity}
Put \(m_A(g)=\avg{\sigma_A}_{J}\) and let \(\widehat m_A(\alpha)\) be its coefficients in the orthonormal product Hermite basis, with \(\alpha\in\{0,1,\ldots\}^E\). Then
\begin{equation}\label{eq:spectral}
 \E[\sigma_A\tau_A]=\sum_\alpha q^{w(\alpha)}\widehat m_A(\alpha)^2,\qquad
 w(\alpha)=
 \begin{cases}
 |\{e:\alpha_e>0\}| &\text{under resampling},\\
 \sum_e\alpha_e &\text{under Ornstein--Uhlenbeck noise}.
 \end{cases}
\end{equation}
A nonzero coefficient requires \(\bd F_\alpha=A\), where \(F_\alpha=\{e:\alpha_e\text{ is odd}\}\). In particular the left side belongs to \([0,1]\) and is at most \(q^b\) whenever every \(F\) with \(\bd F=A\) has at least \(b\) edges. If there is no such \(F\), it vanishes.
\end{lemma}

\begin{proof}
For clarity, the normalized polynomials \(h_j\) are given by
\[
  e^{zu-z^2/2}=\sum_{j\ge0} h_j(u)\,\frac{z^j}{\sqrt{j!}}.
\]
For a pair of standard normals with correlation \(q\), the expectation of the product of the two generating functions with parameters \(z,v\) is \(e^{qzv}\). Comparing coefficients gives orthonormality at \(q=1\) and the factor \(q^j\) in degree \(j\) under Gaussian noise. For resampling each positive degree has factor \(q\) by centering. Taking products and using conditional independence of the spin samples yields \eqref{eq:spectral}. The expansion is valid in \(L^2\) since \(|m_A|\le1\). For completeness, a function in Gaussian \(L^2\) orthogonal to all polynomials gives a finite signed measure upon multiplication by the Gaussian law. Its Laplace transform is entire by Cauchy--Schwarz, with all derivatives zero at the origin, so Fourier uniqueness gives the zero measure.

For a vertex \(x\), negate the \(g_e\) on all incident edges. Flipping \(\sigma_x\) preserves the energy under this change, hence carries one Gibbs law to the other, including at \(\beta=\infty\). The function \(m_A\) acquires sign \((-1)^{\ind_{\{x\in A\}}}\), and the basis polynomial acquires sign \((-1)^{\sum_{e\ni x}\alpha_e}\). Invariance of the Gaussian law forces these signs to agree at every \(x\) for a nonzero coefficient. This is the claimed boundary condition. Now \(w(\alpha)\ge |F_\alpha|\) and \(\sum_\alpha\widehat m_A(\alpha)^2\le1\).
\end{proof}

For \(d(x,y)>r\), any \(F\) of size at most \(r\) with \(\bd F=\{x,y\}\) must have \(x\) and \(y\) in distinct components. Each of those components has singleton boundary, so \(x,y\in S_r\). Thus outside the near pairs and \(S_r\times S_r\), Lemma~\ref{lem:parity} bounds \(\E[\sigma_x\sigma_y\tau_x\tau_y]\) by \(q^{r+1}\). Counting ordered pairs, including the diagonal among the near pairs, proves the upper bound of \eqref{eq:two}.

\subsection{A Gaussian shift on a witness}

\begin{lemma}\label{lem:lower}
For standard Gaussian couplings and the parameters of Theorem~\ref{thm:criterion}, every \(x\in S_r\) satisfies \(\E[\sigma_x\tau_x]\ge c_r>0\) for both perturbations.
\end{lemma}

\begin{proof}
Fix a witness \(F\) and let \(U=\bigcup_{e\in F}e\), so \(|U|\le r\Delta\). We first show for \(m(g)=\avg{\sigma_x}_g\) that
\begin{equation}\label{eq:shift}
 \E m(g+s\ind_F)\ge\tfrac12
\end{equation}
for a fixed \(s>0\) independent of the volume and the witness. Put \(M=8Dr\Delta\). At most \(Dr\Delta\) edges meet \(U\), so by Markov's inequality,
\[
 \Prob\left\{\sum_{e:\,e\cap U\ne\varnothing}|g_e|\le M\right\}\ge 7/8 .
\]
On this event, freeze any spins outside \(U\). A configuration with \(\sigma_x=-1\) has at least one negative edge product on \(F\). Replacing all spins in \(U\) by \(+1\) increases the shifted Hamiltonian by at least \(2s-2M\). Indeed, all the shifted terms then have positive spin product and the unshifted part loses at most \(2M\).

Choose \(s>M\) so that \(2^{r\Delta}e^{-2\beta(s-M)}\le1/8\) for finite \(\beta\). Relative to the single all-plus choice inside \(U\), this bounds the total conditional weight ratio of configurations with \(\sigma_x=-1\). At \(\beta=\infty\) any \(s>M\) rules out such maximizers. Allowing for the exceptional probability \(1/8\), the average probability of a negative spin is at most \(1/4\), proving \eqref{eq:shift}.

For Gaussian noise, realize the original and perturbed inputs as
\[
 g=\sqrt q\, Z+\sqrt{1-q}\,Y,\qquad
 \widetilde g=\sqrt q\, Z+\sqrt{1-q}\,\widetilde Y
\]
using independent standard Gaussian vectors \(Z,Y,\widetilde Y\). Put \(u(Z)=\E[m(g)\mid Z]\). Then \(\E[\sigma_x\tau_x]=\E u(Z)^2\). The density
\[
 L(Z)=\exp\left(\frac{s}{\sqrt q}\sum_{e\in F} Z_e-\frac{s^2|F|}{2q}\right)
\]
shifts \(Z\) by \((s/\sqrt q)\ind_F\), by completing the square. Thus \(\E[Lu]=\E m(g+s\ind_F)\) and \(\E L^2=e^{s^2|F|/q}\). Cauchy--Schwarz gives
\[
 \E[\sigma_x\tau_x]\ge \frac{(\E[Lu])^2}{\E L^2}
 \ge \tfrac14 e^{-s^2 r/q}=:c_r .
\]
The resampling weights in \eqref{eq:spectral} dominate the Gaussian weights term by term, so the same bound holds for resampling.
\end{proof}

Lemma~\ref{lem:parity} gives nonnegativity at all other vertices. Averaging Lemma~\ref{lem:lower} yields \(\E R\ge c_r\delta_r\). This proves \eqref{eq:two} by Jensen's inequality. Finally \(\max_x |B_r(x)|\le\sum_{j=0}^r[D(\Delta-1)]^j\). For fixed \(r\), the ball fraction tends to zero. Taking the limit superior in the upper bound and then sending \(r\) to infinity proves sufficiency. The lower bound gives necessity for each fixed \(r\).

\section{A transitive example with odd edge size}

The change from spins to interaction products is familiar from XORSAT. Foini, Krzakala and Zamponi express the spin overlap through products of plaquette variables in \cite[eq.~(23)]{FKZ}. Placke and coauthors describe the reduction to unconstrained interaction products for a parity check matrix of full row rank \cite[\S III A]{PS}. For the next example the inverse also has bounded support. This lets us compute the limiting overlap directly.

\begin{theorem}\label{thm:ring}
For every odd \(k\ge3\) and \(n\ge4\) there is a connected, vertex-transitive, \(k\)-uniform, \(k\)-regular hypergraph on \(n(k-1)\) vertices with \(|B_r(x)|\le(k-1)(2r+1)\) and \(\delta_k=1\). Fix \(0<\beta\le\infty\), \(0<q<1\) and either Gaussian perturbation. Set
\[
 b_\beta(u)=\tanh(\beta u)\quad(\beta<\infty),\qquad
 b_\infty(u)=\operatorname{sgn}(u),\quad \operatorname{sgn}(0)=0,
 \qquad
 a=\E[b_\beta(J_e)b_\beta(\widetilde J_e)] .
\]
Then \(a>0\) and, for all \(v>0\),
\begin{equation}\label{eq:ring}
 \E R=a^k,\qquad \Prob\{|R-a^k|\ge v\}\le 2e^{-nv^2/6}.
\end{equation}
The same conclusions hold under resampling for any fixed i.i.d.\ symmetric coupling law with \(\Prob(J_e\ne0)>0\). In that case \(a=q\,\E b_\beta(J_e)^2\).
\end{theorem}

\begin{proof}
Let \(m=k-1\), take cyclic cells \(C_i=\{(i,j):1\le j\le m\}\), \(i\in\mathbb Z/n\mathbb Z\), and put
\[
 e_{i,j}=C_i\cup\{(i+1,j)\}.
\]
Each vertex is in all \(m\) outgoing edges of its cell and one incoming edge. These distinct edges have size \(k\), and the cells are connected in succession. Cell translations and simultaneous permutations of the labels \(j\) act transitively. A step changes the cyclic index by at most one, giving the ball bound.

Write \(p_i=\prod_{j=1}^m\sigma_{i,j}\) and \(y_{i,j}=\sigma_{e_{i,j}}=p_i\sigma_{i+1,j}\). Since \(m\) is even,
\[
 \prod_{j=1}^m y_{i,j}=p_{i+1},
 \qquad
 \sigma_{i+1,j}=y_{i,j}\prod_{\ell=1}^m y_{i-1,\ell}.
\]
The second identity gives a witness of size \(k\) at every vertex. The map \(\sigma\mapsto y\) is injective and hence bijective, since it acts between sets of the same finite size. The formulas use cyclic indices throughout, including when \(n\) is odd.

The Hamiltonian in these variables is \(\sum_{i,j}J_{e_{i,j}}y_{i,j}\). Conditional on the disorder, the \(y_{i,j}\) are independent signs with means \(b_\beta(J_{e_{i,j}})\). At zero temperature the coordinates with zero coupling remain independent fair signs by the uniform choice of maximizer. With \(\widetilde y\) the corresponding variables of \(\tau\), the signs \(z_{i,j}=y_{i,j}\widetilde y_{i,j}\) are therefore independent under the joint law, each of mean \(a\). Under resampling the independent part contributes zero by symmetry, giving the asserted formula. Under Gaussian noise the Hermite expansion of the nonzero function \(b_\beta\) gives a sum of squared coefficients with strictly positive weights \(q^j\), so \(a>0\).

Each site overlap is a product of \(k\) distinct \(z\)'s and has mean \(a^k\). The average \(W_i\) of the site overlaps in \(C_{i+1}\) is a function of rows \(i\) and \(i-1\) of \(z\). Color the cycle with at most three colors by alternating two and using a third at the last cell if needed. Within each color class the \(W_i\) are independent. For a random variable \(W\) in \([-1,1]\),
\(\log\E e^{h(W-\E W)}\le h^2/2\), since the second derivative is a variance under an exponential tilt and is at most one. Applying H\"older's inequality with three factors, one per color class, yields
\[
 \E\exp\left(h\sum_i(W_i-a^k)\right)\le \exp(3nh^2/2).
\]
Applying Markov's inequality at \(h=\pm v/3\) gives \eqref{eq:ring}.
\end{proof}

For fixed \(k\) and \(n\to\infty\), this gives \(R\to a^k\) in mean square. At \(k=3\), the two spins per cell give the explicit formula \(\sigma_{i+1,j}=y_{i,j}y_{i-1,1}y_{i-1,2}\). The bound on balls meets \cite[Assumption 1.1(i)]{CKS}, and the number of vertices grows linearly with \(n\). The limiting overlap comes from a local bias in a system with independent interaction products. This example concerns the uncentered site overlap and makes no assertion of a glass phase transition.

\section{Even interactions and higher moments}

Assume now that every edge size is even. Use the couplings \(J_e=f_e(g_e)\) and either perturbation of the Gaussian inputs from Lemma~\ref{lem:parity}. Write \(\xi_x=\sigma_x\tau_x\) and define
\[
 K(x,y)=q^{2d(x,y)/\Delta},\qquad q^\infty=0 .
\]
The next bound uses no degree or growth assumption.

\begin{theorem}\label{thm:pair}
For \(0\le\beta\le\infty\), every integer \(m\ge1\) and every tuple \(x_1,\ldots,x_{2m}\), allowing repetitions,
\begin{equation}\label{eq:matching}
 0\le \E\prod_{i=1}^{2m}\xi_{x_i}
 \le \max_{\pi}\prod_{\{i,j\}\in\pi} K(x_i,x_j),
\end{equation}
where \(\pi\) runs over pairings of the \(2m\) indices. For real weights \(a_x\) put
\[
 X=\sum_x a_x\xi_x,\qquad B=\sum_{x,y}|a_xa_y|K(x,y).
\]
Then \(\E X^{2m}\le(2m-1)!!\,B^m\) and \(\E e^{\lambda X}\le e^{\lambda^2 B/2}\) for every real \(\lambda\).
\end{theorem}

\begin{proof}
Let \(A\) consist of the vertices appearing an odd number of times. The product on the left of \eqref{eq:matching} is \(\sigma_A\tau_A\). For any \(F\) with \(\bd F=A\), pair up the vertices of each edge in \(F\) arbitrarily, drawing an ordinary edge for each pair. The resulting multigraph has odd-degree set \(A\) and at most \(\Delta|F|/2\) edges.

In each component with odd vertices, add an auxiliary vertex joined once to each odd vertex. All degrees are then even. An Euler tour cut at the auxiliary vertex pairs the odd vertices by trails with disjoint edges. Their total length in the original multigraph is at most \(\Delta|F|/2\). Each step has hypergraph distance one. Pair off repeated occurrences at their own vertex first, leaving one index at each vertex of \(A\) for these trails. We obtain a pairing with
\[
 \sum_{\{i,j\}\in\pi} d(x_i,x_j)\le \Delta |F|/2 .
\]
Consequently \(q^{|F|}\) is bounded by the maximum on the right of \eqref{eq:matching}. Apply this to each contributing \(F_\alpha\) in \eqref{eq:spectral}, using \(q^{w(\alpha)}\le q^{|F_\alpha|}\) and Parseval's inequality. This also covers an empty boundary or the absence of any contributing coefficient.

In the expansion of \(X^{2m}\), take absolute values of the weights and bound the maximum by the sum over pairings. For each pairing, summing the indices independently gives \(B^m\). There are \((2m-1)!!\) pairings. Odd moments vanish since one can flip all spins of \(\sigma\) while preserving its Gibbs law. Summing the exponential series for the bounded variable \(X\), using \((2m-1)!!/(2m)!=1/(2^m m!)\), proves the claim.
\end{proof}

A single edge of even size \(\Delta\ge4\) illustrates the role of \(K\). For uniform ground states with Gaussian couplings and resampling, the product of all \(\Delta\) site overlaps has expectation \(q\). Every distinct pair has expectation zero by the boundary condition. Every pairing in \eqref{eq:matching} has weight \(q\), so the distance exponent \(2/\Delta\) is sharp in that inequality.

\begin{corollary}\label{cor:tail}
Suppose \(\max_x |B_r(x)|\le A r^\theta\) for integers \(r\ge1\), with \(\theta>0\). Set \(t=-\log q\). There exists \(c>0\) depending only on \(A,\theta,\Delta\) such that for \(v>0\),
\[
 \Prob\{|R|\ge v\}\le 2\exp\bigl(-cN\min(t,1)^\theta v^2\bigr).
\]
In particular one can take \(\theta=d\) on nearest-neighbor boxes in \(\mathbb Z^d\). With \(L=cN\min(t,1)^\theta v^2\), the conditional probability of this event given the two disorders is at most \(\sqrt{2}\,e^{-L/2}\) outside a set of disorder pairs of probability at most \(\sqrt{2}\,e^{-L/2}\).
\end{corollary}

\begin{proof}
Set \(a_x=1/N\) and \(h=2t/\Delta\). By integrating over radii,
\[
 \sum_y e^{-h d(x,y)}
 =\int_0^\infty h e^{-hs}|B_{\lfloor s\rfloor}(x)|\,ds
 \le 1+A h^{-\theta}\int_0^\infty e^{-u}u^\theta\,du .
\]
Thus \(B\le C/(N\min(t,1)^\theta)\). Applying the exponential moment bound at \(\lambda=\pm v/B\) proves the first assertion. A lattice ball lies in a cube of side \(2r+1\), and the conditional bound follows by Markov's inequality.
\end{proof}

\end{document}